\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Domino insertion and cells in type B},pdfauthor={Qiyue Tang},pdfsubject={The cell conjectures of Bonnafe, Geck, Iancu and Lam}}
\allowdisplaybreaks[1]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\newcommand{\SSS}{\mathcal S}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\SDT}{\operatorname{SDT}}
\newcommand{\MT}{\operatorname{MT}}
\newcommand{\OC}{\operatorname{OC}}
\newcommand{\HC}{\operatorname{HC}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\negnum}{\operatorname{neg}}
\newcommand{\transpose}{\mathsf t}
\newcommand{\cellchar}{\chi}
\numberwithin{equation}{section}

\title[Domino insertion and cells in type B]{Domino insertion and cells in type $B$}
\author{Qiyue Tang}
\address{School of Mathematical Sciences, Tsinghua University, Beijing, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{November 12, 2026}

\begin{document}
\begin{abstract}
We prove Conjectures A, A$^{+}$, and B of Bonnaf\'e, Geck, Iancu, and Lam on Kazhdan--Lusztig cells in type $B$.
\end{abstract}
\maketitle

\section{Introduction}

Kazhdan and Lusztig introduced the canonical basis of a Hecke algebra,
its cells, and the associated representations in \cite{KL}.
In the symmetric group, the Robinson--Schensted correspondence describes
the one-sided cells by tableau fibres and the two-sided cells by shape.
For a Hecke algebra with unequal parameters, the cells also depend on
the weight function. Lusztig's work \cite{LusztigCells,Lusztig} provides
the general framework for this dependence.

Let $W_n$ be the group of signed permutations on $n$ letters, with simple
reflections $t,s_1,\ldots,s_{n-1}$. In one-line notation, right multiplication
by $t$ changes the sign of the first letter, and right multiplication by
$s_i$ interchanges positions $i$ and $i+1$. Put $W_0=\{1\}$.
Let $\Gamma$ be a totally ordered abelian group and let $L:W_n\to\Gamma$
be the weight function defined by
\[
 L(t)=b>0,\qquad L(s_i)=a>0.
\]
Thus $L(xy)=L(x)+L(y)$ whenever the Coxeter lengths satisfy
$\ell(xy)=\ell(x)+\ell(y)$. A standard parabolic subgroup is generated
by a subset of these simple reflections.

Several ranges of positive integer weights were understood before the domino
conjectures were formulated. Garfinkle's work on primitive ideals
\cite{GarfI,GarfII,GarfIII} gives the equal-parameter description by
domino tableaux and open cycles; see \cite[Theorem~4.4]{BGIL}.
Lusztig's fixed-point comparison with type $A$ gives the ratios
$b/a=1/2$ and $3/2$ \cite[Theorem~11]{LusztigCells},
as explained in \cite[Theorem~3.14]{BGIL}.
Bonnaf\'e and Iancu \cite[Theorem~7.7 and Proposition~7.9]{BI}
described asymptotic left cells by recording bitableaux and proved
that their representations are irreducible. Bonnaf\'e
\cite[Corollary~3.6 and Corollary~5.2]{BonnafeAsym}
determined the two-sided cells and established the specialization
range $b>(n-1)a$. These descriptions suggested an interpolation
by domino tableaux with varying staircase core.

For each nonnegative integer $j$, rank-$j$ domino insertion is a bijection
from $W_n$
\[
 w\longmapsto \bigl(P^j(w),Q^j(w)\bigr)
\]
onto the pairs of standard domino tableaux of the same shape and core
$\delta_j=(j,j-1,\ldots,1)$, with exactly $n$ labelled dominoes each;
$\delta_0=\varnothing$. Here $P^j(w)$ is the insertion tableau and
$Q^j(w)$ the recording tableau.
Garfinkle's algorithms for ranks zero and one were extended to arbitrary
staircase cores by van Leeuwen \cite[\S4.2]{vanLeeuwen}; Lam
\cite{Lam} developed the corresponding growth-diagram description.
Write $\lambda_j(w)$ for their common shape. Define equivalence
relations on $W_n$ by
\begin{align*}
 x\mathrel{\LL_j}y&\quad\Longleftrightarrow\quad Q^j(x)=Q^j(y),\\
 x\mathrel{\RR_j}y&\quad\Longleftrightarrow\quad P^j(x)=P^j(y),\\
 x\mathrel{\SSS_j}y&\quad\Longleftrightarrow\quad \lambda_j(x)=\lambda_j(y).
\end{align*}
For equivalence relations $E,F$, their join $E\vee F$ is the smallest
equivalence relation containing both, or equivalently the transitive
closure of $E\cup F$.

Geck \cite[Conjecture~2.17]{GeckCompute} predicted the parameter
chambers, the integer walls up to $n-1$, and the asymptotic range,
and recorded an independent formulation due to Bonnaf\'e.
The joint left-cell conjecture of Bonnaf\'e, Geck, Iancu, and Lam
was already stated in Bonnaf\'e's 2005 habilitation synthesis
\cite[\S3.B.2, Conjecture~2]{BonnafeHDR}: for positive real ratios,
recording fibres describe the open chambers, and the partition
at an integer wall is the common coarsening generated by its
two neighbouring partitions. Iancu's report on the March--April
2006 Oberwolfach meeting \cite{IancuReport} describes the same
joint project and its asymptotic, off-wall, and wall cases.
The 2006 preprint of \cite{BGIL} was revised in 2007 and published
in 2010. In the revised numbering, Conjecture A concerns
$a=2$, $b=2r+1$; Conjecture A$^+$
extends the rank-$r$ description to the whole interval
$ra<b<(r+1)a$ in an ordered abelian group. Conjecture B describes
the wall $b=ra$ as the join of the two adjacent tableau-fibre
relations. The paper proves the preceding special cases and
records cell computations through rank six.

The choice $a=2$, $b=2r+1$ also has a representation-theoretic
origin. The corresponding finite-field specializations of these
Hecke algebras occur as endomorphism algebras of induced cuspidal
representations of finite unitary groups. Their irreducible modules
parametrize the corresponding unipotent representations labelled
by partitions with core $\delta_r$ \cite[Remark~1.1]{BGIL}.

Pietraho \cite[Theorem~3.6]{PietE} identified the join of adjacent
recording-fibre relations with moving through noncore open cycles.
He subsequently expressed constructible characters as sums over
the shapes in such cycle families \cite[Corollary~4.6]{PietC}.
Geck's identification of constructible and cell characters
\cite{GeckC,GeckErr} supplies the representation-theoretic connection,
subject to Lusztig's properties P1--P15.
Under these properties, the integer-wall classification is already
stated in \cite[Corollary~5.7(2)]{PietM}.
The inclusion theorem used there was proved by Bonnaf\'e
\cite{BonnafeCells} and corrected in \cite{BonnafeErr}.
The corrected Theorem~1 retains the inclusion of combinatorial
cells in Kazhdan--Lusztig cells at every positive integer wall.
The correction restricts the proof of the general inclusion to
these walls and the previously known asymptotic range.

Further unconditional results concern the last wall and the
asymptotic range. Howse \cite[Theorem~8.8]{Howse} characterized
left cells by generalized Vogan classes for $b/a\geq n-1$.
Howse and Pietraho \cite[Theorem~4.12]{HP} obtained the predicted
rank-$(n-2)$ cycle description at $b/a=n-1$.
For arbitrary positive integer weights, the finite-type argument
in \cite[\S4]{Tang} proves P1--P15 and identifies the off-wall
cells within the same induction on $n$.
Together with the wall argument, this gives the following theorem.

\begin{theorem}\label{thm:main}
Let $\sim_L,\sim_R,\sim_{LR}$ be the Kazhdan--Lusztig cell equivalence
relations for $(W_n,L)$.
\begin{enumerate}
\item If $r\in\Z_{\geq0}$ and $ra<b<(r+1)a$, then
\[
 \sim_L=\LL_r,\qquad \sim_R=\RR_r,\qquad \sim_{LR}=\SSS_r.
\]
\item If $r\in\Z_{\geq1}$ and $b=ra$, then
\[
 \sim_L=\LL_{r-1}\vee\LL_r,\qquad
 \sim_R=\RR_{r-1}\vee\RR_r,\qquad
 \sim_{LR}=\SSS_{r-1}\vee\SSS_r.
\]
\end{enumerate}
\end{theorem}

Part (1) is Conjecture A$^+$ of \cite{BGIL}; its specialization
$a=2$, $b=2r+1$ is Conjecture A. Part (2) is Conjecture B.
All the inequalities in the theorem are interpreted in $\Gamma$.

For positive integer weights, part (1) is the off-wall result of
\cite[Theorem~4.1, Lemma~4.4, and \S4.4]{Tang}.
We state that input, including its parabolic consequences, in
Proposition~\ref{prop:finite}. Our proof of part (2) revisits the
character comparison in \cite[Lemma~5.5 and Theorem~5.6]{PietM}. We use the identity
\[
 \langle\cellchar_C,\cellchar_{C'}\rangle
   =|\mathcal S(C)\cap\mathcal S(C')|,
\]
where $\cellchar_C$ is the cell character in the convention of
Section~\ref{subsec:hecke}, and $\mathcal S(C)$ is the set of
rank-$(r-1)$ recording shapes of $C$ on the wall $b=ra$.
It identifies the shape sets of cells with the same character.
Truncated induction and a dimension count then identify their
characters with the corresponding shape sums and show that each
cell contains one cycle family. This gives the comparison required
in the proof of \cite[Lemma~5.5]{PietM}.
For ordered-group parameters we give the finite-support specialization
argument explicitly; its antecedents include
\cite[Proposition~2.10]{GeckCompute} and
\cite[\S5]{BonnafeSemi}.

The additional dominance assertion in \cite[Remark~1.2(c$^+$)]{BGIL}
concerns the two-sided preorder.
Geck--Iancu \cite[Remark~7.12]{GI} reported a closely related example of
Bonnaf\'e for the induction preorder on irreducible characters.
That preorder is related to the Kazhdan--Lusztig preorder by the
implication in \cite[Remark~2.6]{GI}. Subsequent work of Guilhot
and Jacon \cite{GJ} describes the induction order by symbols for
integer ratios. Remark~\ref{rem:counterexample} gives a direct
Kazhdan--Lusztig counterexample at $a=2$, $b=1$ in $W_5$.
Its proof uses folding, explicit insertion, and the
canonical-basis recursion.

\section{Conventions and the finite-type input}

\subsection{Hecke algebras and cells}\label{subsec:hecke}
Let $\A=\Z[\Gamma]$, with basis elements $e^\gamma$ for $\gamma\in\Gamma$.
We use the normalized standard basis $(N_w)_{w\in W_n}$ of the Hecke
algebra $H$. Its multiplication is determined by
$N_xN_y=N_{xy}$ when $\ell(xy)=\ell(x)+\ell(y)$ and by
\[
 (N_s-e^{L(s)})(N_s+e^{-L(s)})=0.
\]
The bar involution sends $e^\gamma$ to $e^{-\gamma}$ and $N_w$ to
$N_{w^{-1}}^{-1}$. Our canonical basis is characterized by
\begin{equation}\label{eq:canonical}
 \overline{C_w}=C_w,\qquad
 C_w=N_w+\sum_{x<w}p_{x,w}N_x,
 \qquad p_{x,w}\in\bigoplus_{\gamma<0}\Z e^\gamma.
\end{equation}
Here $<$ is Bruhat order. Set $p_{w,w}=1$ and $p_{x,w}=0$
when $x\nleq w$. In particular $C_s=N_s+e^{-L(s)}$.
Write $x\leftarrow_L y$ if $C_x$ has nonzero coefficient in $C_sC_y$
for some simple reflection $s$. The reflexive transitive closure is
$\leq_L$. Right multiplication defines $\leq_R$, and their joint
transitive closure is $\leq_{LR}$. Mutual comparability gives the three
cell equivalence relations. For a left cell $C$ and $c\in C$, its
left cell module is
\[
 M_C=
 \left(\bigoplus_{x\leq_L c}\A C_x\right)
 \Big/
 \left(\bigoplus_{\substack{x\leq_L c\\x\notin C}}\A C_x\right).
\]
Both sums are left ideals, and the residue classes indexed by $C$
form an $\A$-basis.

For integer weights work over $\Z[v,v^{-1}]$, with $e^1=v$. The character $\cellchar_C$ is
obtained from $M_C$ by twisting with the $\A$-linear algebra involution
\begin{equation}\label{eq:dagger}
 N_s^\dagger=-N_s^{-1}
\end{equation}
and then specializing at $v=1$. This is the ordinary character in
the constructible-character convention of \cite{GeckC,GeckErr};
in particular $\cellchar_C(1)=|C|$.
The sign character $\sgn$ takes every simple reflection to $-1$.
The common sign twist preserves character inner products, where
\[
 \langle\chi,\psi\rangle_V
   =\frac1{|V|}\sum_{w\in V}\chi(w)\overline{\psi(w)}
\]
for characters of a finite group $V$; omit $V$ when it is $W_n$.
The longest-element singleton in a symmetric group affords the sign
character in this convention.

\subsection{Domino tableaux and character labels}
A partition $p=(p_1,p_2,\ldots)$ is identified with its diagram
$\{(i,j):1\leq j\leq p_i\}$. Its size is $|p|=\sum_i p_i$,
and $p^{\transpose}$ is its transpose. Its $2$-core is the
partition left after removing rim dominoes until none remains.
A standard domino tableau of rank $q$ has core $\delta_q$, filled with
zeroes, and $n$ dominoes labelled $1,\ldots,n$. Each positive label
occupies two adjacent squares, and labels weakly increase along rows
and columns. Write $\SDT_q(p)$ for the set of these tableaux of
shape $p$, so $|p|=2n+q(q+1)/2$, and write $\sh T$ for a
tableau's shape.
We use the insertion conventions of \cite[\S3]{BGIL}.
Inversion interchanges $P^q$ and $Q^q$, and multiplication by the longest
element $w_0=(-1,-2,\ldots,-n)$ transposes both tableaux
\cite[Proposition~3.6]{BGIL}.

For a partition $p$ of size $2n+q(q+1)/2$ with core $\delta_q$,
fix its two-quotient as follows.
Pad $p$ to a length $k$ with $k\equiv q+1\pmod2$ and form the beta
numbers $p_i+k-i$. Separate the even and odd numbers; divide the even
ones by two and subtract one from the odd ones before dividing by two.
If the resulting decreasing lists are $a_1>\cdots>a_e$ and
$b_1>\cdots>b_o$, put
\[
 \alpha_i=a_i-e+i,\qquad \beta_i=b_i-o+i,
\]
omitting zero parts. The even runner is first.
For fixed $q$, this construction is a bijection with the bipartitions
of $n$, namely the ordered pairs $(\alpha,\beta)$ of partitions
such that $|\alpha|+|\beta|=n$ \cite[\S2.4]{vanLeeuwen}.
Under $W_n=C_2\wr\mathfrak S_n$, where $C_2=\{1,-1\}$,
$\alpha$ uses the trivial character of $C_2$ and $\beta$ the nontrivial
character. Denote the associated ordinary irreducible character by $E_p$.
Increasing $k$ by two adds one zero on each runner and shifts its other
entries by one; the subtracted staircases change by the same amount.
Thus the label is unchanged. In these conventions
\cite[Theorem~4.2 and Corollary~4.4]{PietM},
\begin{equation}\label{eq:quotient}
 E_{p^{\transpose}}=E_p\otimes\sgn,\qquad
 \dim E_p=\binom{n}{|\alpha|}f^\alpha f^\beta
          =|\SDT_q(p)|,
\end{equation}
where $f^\alpha$ counts ordinary standard tableaux of shape $\alpha$.
The bipartition representation is induced from
$C_2^n\rtimes(\mathfrak S_{|\alpha|}\times\mathfrak S_{|\beta|})$,
whose index is $\binom{n}{|\alpha|}$; its two Specht factors have
dimensions $f^\alpha$ and $f^\beta$.
For the last equality, adding one domino moves one bead by one position
on its runner and adds a box to the corresponding quotient partition.
A standard domino tableau is a chain of these additions. Such a chain
is specified by a standard tableau on each quotient and an interleaving
of their $|\alpha|$ and $|\beta|$ additions, giving the binomial factor.
Thus a fixed recording tableau of shape $p$ has exactly $\dim E_p$
preimages under domino insertion.

\begin{proposition}[Finite-type input]\label{prop:finite}
For every $n$ and all positive integers $a,b$, $(W_n,L)$ satisfies
Lusztig's properties P1--P15 \cite[\S14.2]{Lusztig}, as do all its
standard parabolic subgroups. If $r\in\Z_{\geq0}$ and
$ra<b<(r+1)a$, its left cells
are the fibres of $Q^r$, and its right cells are the fibres of $P^r$.
\end{proposition}
\begin{proof}
The assertions for $W_n$ are
\cite[Theorem~4.1, Lemma~4.4, and \S4.4]{Tang}.
The off-wall classification is established in the same induction
as P1--P15, before the integer-wall specialization step.

Every standard parabolic is a product of a group $W_m$ with
parameters $(a,b)$ and symmetric groups with equal parameter $a$.
The first factor is covered by the finite-type theorem and the
other factors by the equal-parameter theorem
\cite[Chapter~15]{Lusztig}. P1--P15 pass to these products
\cite[Lemma~4.14]{Tang}: the canonical bases and structure constants
factor, the $a$-values add, and the preorders are componentwise.
\end{proof}

For integer weights, write
$C_xC_y=\sum_z h_{x,y,z}C_z$ and set
$\mathbf a(z)=\max_{x,y}\deg_v h_{x,y,z}$, taking the degree of
zero to be $-\infty$.

\begin{lemma}\label{lem:joins}
For positive integer weights,
\[
 \sim_{LR}=\sim_L\vee\sim_R.
\]
For every rank $j$, independently of parameters,
$\LL_j\vee\RR_j=\SSS_j$.
\end{lemma}
\begin{proof}
If $x\sim_{LR}y$, concatenate directed mixed left/right paths in both
directions. Proposition~\ref{prop:finite} supplies P4, P9, and P10.
By P4, $\mathbf a$ is monotone along the resulting closed path and hence
constant there. P9 and P10 turn each left or right edge into the
corresponding equivalence. The reverse containment follows from the
definitions. This is also \cite[Lemma~1]{GeckErr}.
For the second equality, every pair of same-shape tableaux occurs.
Thus $(P,Q)$ and $(P',Q')$ of the same shape can be connected through
$(P',Q)$. Each step preserves one tableau.
\end{proof}

\section{The integer wall}

Throughout this section $a,b$ are positive integers, $b=ra$ with
$r\geq1$, and $q=r-1$. The tableau rank $q$ remains fixed when
the group rank varies.

\subsection{Cycle families}
Let $T$ be a standard domino tableau of rank $q$ with $n$ dominoes.
A square $(i,j)$ is variable if $i+j\equiv q\pmod2$, and fixed
otherwise. Let $T(i,j)$ be its label. Put the label $0$ outside
the positive quadrant, and $+\infty$ at positive-coordinate
squares outside the diagram.
For the domino $D(k)$ with fixed square $(i,j)$, its alternative
domino $D'(k)$ retains $(i,j)$ and chooses its other square by
\[
\begin{array}{c|c|c}
\text{other square of }D(k)&\text{comparison}&\text{other square of }D'(k)\\ \hline
(i+1,j)\text{ or }(i,j-1)&k<T(i-1,j+1)&(i-1,j)\\
 &k>T(i-1,j+1)&(i,j+1)\\[2pt]
(i-1,j)\text{ or }(i,j+1)&k<T(i+1,j-1)&(i,j-1)\\
 &k>T(i+1,j-1)&(i+1,j)
\end{array}
\]
A cycle is a connected component of labels under intersection of an
old domino with an alternative domino. Moving through a cycle replaces
its $D(k)$ by $D'(k)$; denote the result by $\MT(T,c)$.
A cycle is open when the move removes one square from the tableau
or adds it to the core, and adds one square to the diagram.
Call these its beginning and ending squares.
It is noncore if both endpoints lie beyond the core boundary,
namely $i+j>q+2$. Let $\OC^*(T)$ be the noncore open cycles.
Their moves are independent involutions and preserve rank
\cite[\S2.3]{PietC}. For $U\subseteq\OC^*(T)$,
$\MT(T,U)$ denotes their simultaneous, commuting moves.

Set
\begin{equation}\label{eq:family}
 \mathcal F_q(T)=
 \{\MT(T,U):U\subseteq\OC^*(T)\},\qquad
 D_q(T)=\{w:Q^q(w)\in\mathcal F_q(T)\}.
\end{equation}
The sets $D_q(T)$ are the combinatorial left cells of rank $q$.
For any $X\subseteq W_n$, put
$\mathcal S(X)=\{\sh Q^q(w):w\in X\}$.
Define $x\mathrel{D_q}y$ by
$Q^q(x)\in\mathcal F_q(Q^q(y))$.
Then \cite[Theorem~3.6]{PietE} gives
\begin{equation}\label{eq:rankjoin}
 D_q=\LL_q\vee\LL_{q+1}.
\end{equation}

We also need the boundary description of the cycle families
\cite[\S\S2.2--2.3 and Proposition~3.3]{PietC}.
For a partition $p$ with core $\delta_q$, let $\HC(p)$ be the set
of addable or removable squares $(i,j)$ with
$i+j\equiv q\pmod2$ and $i+j>q+1$, and let $\kappa_p$ count those
already in $p$. The beginning squares of the noncore open cycles
are exactly these $\kappa_p$ filled squares; any additional
core-adjacent squares in $\HC(p)$ are empty.
Each beginning is paired with a distinct empty ending square.
Choosing the filled member of each pair gives the shapes in the family.
The moves are independent, and distinct choices change distinct
endpoint squares. Consequently
\begin{equation}\label{eq:cubesize}
 |\mathcal F_q(T)|
 =|\{\sh U:U\in\mathcal F_q(T)\}|=2^{\kappa_p},
 \qquad p=\sh T.
\end{equation}
Moving through a noncore cycle exchanges one filled endpoint
with one empty endpoint and preserves $\HC(p)$. Thus $\kappa_p$
is constant on the family.

\subsection{Characters and truncated induction}
Let $\Irr(V)$ be the ordinary irreducible characters of a standard
parabolic subgroup $V$, identified with its generic Hecke characters
by deformation. For the canonical symmetrizing trace
$\tau(N_w)=\delta_{w,1}$, define the Schur elements $s_E(v)$ by
\[
 \tau(h)=\sum_{E\in\Irr(V)}s_E(v)^{-1}\operatorname{tr}_E(h),
 \qquad a_E=-\tfrac12\min\deg_v s_E(v).
\]
Here $\min\deg_v$ is the least exponent with nonzero coefficient.
These are Lusztig's $a$-values \cite[Corollary~20.7]{Lusztig}.
Let $W$ be $W_n$ or a standard parabolic subgroup of $W_n$.
For an irreducible character $F$ of a standard parabolic $V\subseteq W$,
truncated induction is
\begin{equation}\label{eq:jdefinition}
 J_V^W(F)=
 \sum_{\substack{E\in\Irr(W)\\a_E=a_F}}
 \langle\Ind_V^W F,E\rangle_W\,E,
\end{equation}
extended additively; $\Ind_V^W$ denotes ordinary character induction.
The source and target Schur elements use their respective weights.

Constructible characters are defined recursively as follows
\cite[\S4.1]{GeckC}. The trivial group has its unit character.
For a nontrivial $W$, take $J_V^W(\phi)$ and
$J_V^W(\phi)\otimes\sgn$ for proper standard parabolics $V$ and
constructible characters $\phi$ of $V$.
For a constituent $E$ of $\Ind_V^W F$, one has $a_E\geq a_F$
\cite[Proposition~20.14(a)]{Lusztig}.
Along a standard parabolic chain $V\subseteq U\subseteq W$,
any nonzero induction path $F\to G\to E$ therefore satisfies
$a_F\leq a_G\leq a_E$.
If $a_F=a_E$, equality holds at both steps, proving transitivity
of truncated induction \cite[20.15(a)]{Lusztig}.
It also factors over direct products: Schur $a$-values add
\cite[20.19]{Lusztig}, and equality of the sum forces equality
in each factor.
Here $\boxtimes$ denotes the external tensor product, whose character
on $(g,h)$ is the product of the two factor characters.

The constructible characters of a product are the external products
of constructible characters of its factors.
This follows by induction from the recursion. In the direction of
constructing a product, a final sign twist in one factor is realized
by first twisting the unchanged source factors by their signs and
then taking the full product sign. In the other direction, a proper
parabolic and its final induction factor componentwise, and a full
sign twists each factor. Thus the recursion gives both inclusions.

For $n>0$, every constructible character of $W_n$ has one of the forms
\begin{equation}\label{eq:normalform}
 J_{W_m\times\mathfrak S_\ell}^{W_n}
       (\phi\boxtimes\sgn_\ell),
 \qquad
 J_{W_m\times\mathfrak S_\ell}^{W_n}
       (\phi\boxtimes\sgn_\ell)\otimes\sgn,
 \quad m+\ell=n,\quad \ell\geq1,
\end{equation}
where $\phi$ is constructible and $\sgn_\ell$ is the sign of
$\mathfrak S_\ell$; $m=0$ is allowed.
Indeed, write a proper source as
$W_d\times\prod_i\mathfrak S_{k_i}$, including trivial blocks so that
$d+\sum_i k_i=n$ and $d<n$.
The constructible characters of its symmetric-group factors are
irreducible \cite[Lemma~22.5]{Lusztig}. The character
indexed by a partition is truncated-induced from the signs of the
Young subgroup whose block sizes are its column lengths
\cite[22.5(a)]{Lusztig}.
Refine each symmetric factor accordingly and use transitivity.
Absorb the resulting sign blocks successively into the type-$B$
factor. Every intermediate character is constructible; the last
absorption has the form \eqref{eq:normalform}.
All earlier sign choices stay inside the smaller-rank constructible
characters. This is the reduction of \cite[\S4.2]{PietM}.

Proposition~\ref{prop:finite} supplies P1--P15 for all groups just used.
The corrected inclusion theorem \cite[Theorem~1]{BonnafeErr} places
each $D_q(T)$ inside one left cell.
By \cite[Proposition~6.3]{GeckC}, with \cite{GeckErr}, the left-cell
characters are precisely the constructible characters for $n\geq2$.
For $n=0$ both consist of the unit character; for $n=1$ the two
singleton cells afford the trivial and sign characters, which are
exactly the two constructible characters.
At $b=(q+1)a$, every constructible character is
\begin{equation}\label{eq:constructible}
 \sum_{U\subseteq\OC^*(T)} E_{\sh\MT(T,U)}
\end{equation}
for a standard rank-$q$ tableau $T$
\cite[Corollary~4.6]{PietC}.
The distinct shapes in \eqref{eq:cubesize} give distinct irreducibles,
so these characters are multiplicity-free.
The cell intersection formulas
\cite[Lemma~2.4 and Corollary~2.5]{PietM} therefore give
\begin{equation}\label{eq:cellgram}
 \langle\cellchar_C,\cellchar_{C'}\rangle
       =|C\cap(C')^{-1}|,
 \qquad
 C\cap C^{-1}\text{ consists of involutions}.
\end{equation}

\subsection{The Pieri rule and its coordinates}
Fix $n=m+\ell$, $\ell\geq1$. In this subsection $J$ has source
$W_m\times\mathfrak S_\ell$ and target $W_n$.
For a shape $p$ of rank $q$ with $m$ dominoes, pad by zeroes and put
\[
 p^{I}=(p_1+2,\ldots,p_\ell+2,p_{\ell+1},p_{\ell+2},\ldots).
\]
When $p_\ell=p_{\ell+1}$ and $p_\ell+q-\ell$ is even, also put
\begin{equation}\label{eq:pieri-shapes}
 p^{II}=(p_1+2,\ldots,p_{\ell-1}+2,
                 p_\ell+1,p_{\ell+1}+1,p_{\ell+2},\ldots).
\end{equation}
The character rule \cite[Corollary~4.9]{PietM} is
\begin{equation}\label{eq:pieri}
 J(E_p\boxtimes\sgn_\ell)=
 \begin{cases}
 E_{p^I}+E_{p^{II}},
   &p_\ell=p_{\ell+1}\text{ and }p_\ell+q-\ell\text{ is even},\\
 E_{p^I},&\text{otherwise}.
 \end{cases}
\end{equation}
To derive the formula, pad $p$ with zeroes to a length $k>\ell$ with
$k\equiv q+1\pmod2$, and set $c_i=p_i+k-i$.
The divided even beta row has $q+1$ more entries than the odd row.
Indeed, the core at length $q+1$ has beta numbers
$2q,2q-2,\ldots,0$; moving a bead by two preserves its runner,
and increasing the padding length by two adds one bead on each runner.
These are the two rows of the symbol for $b=(q+1)a$, with its
entries divided by $a$.
The symbol induction rule \cite[22.15 and Lemma~22.17]{Lusztig}
raises the $\ell$ largest entries by one, with multiplicity one
for each choice at a tied cutoff.
Their weakly decreasing multiset is
$\lfloor c_1/2\rfloor,\ldots,\lfloor c_k/2\rfloor$.
Since the $c_i$ are strictly decreasing, a value occurs at most twice,
and a tie at the cutoff is equivalent to
\[
 \left\lfloor c_\ell/2\right\rfloor
 =\left\lfloor c_{\ell+1}/2\right\rfloor
 \quad\Longleftrightarrow\quad
 p_\ell=p_{\ell+1},\quad p_\ell+q-\ell\equiv0\pmod2.
\]
The first choice raises $c_1,\ldots,c_\ell$ by two and gives $p^I$.
At a tie, write $(c_\ell,c_{\ell+1})=(2d+1,2d)$.
The second choice raises $c_1,\ldots,c_{\ell-1},c_{\ell+1}$ by two.
Sorting replaces the boundary pair by $(2d+2,2d+1)$.
The preceding raised entry, if present, is at least $2d+4$,
and the following untouched entry, if present, is at most $2d-1$, so no
other entries change order. Subtracting $k-i$ gives exactly $p^{II}$.
In either case, the size increases by $2\ell$ and the runner
lengths are unchanged. Every shape used in \eqref{eq:pieri}
therefore has core $\delta_q$.

Embed $W_m\times\mathfrak S_\ell$ as the standard subgroup acting
on the first $m$ and last $\ell$ positions, respectively. Its element
$(w,w_{0,\mathfrak S_\ell})$, with $w_{0,\mathfrak S_\ell}$ the
longest permutation on the last block, is
\begin{equation}\label{eq:append}
 \widehat w=(w(1),\ldots,w(m),n,n-1,\ldots,m+1).
\end{equation}
If $K$ is the shape set of $\mathcal F_q(Q^q(w))$, the shape set of
$\mathcal F_q(Q^q(\widehat w))$ is
\begin{equation}\label{eq:pieri-support}
 \{p^I:p\in K\}\ \cup\
 \{p^{II}:p\in K,\ p_\ell=p_{\ell+1},\
                         p_\ell+q-\ell\text{ even}\}.
\end{equation}
We give the local calculation underlying this identity
\cite[Lemma~4.10]{PietM}.
Put $T'=Q^q(w)$, $p=\sh T'$, and $T=Q^q(\widehat w)$.
The appended decreasing positive block adds to row $i$, for
$1\leq i\leq\ell$, a horizontal domino $H_i$ with label $m+i$
and squares
\[
 A_i=(i,p_i+1),\qquad B_i=(i,p_i+2).
\]
The alternative domino of every old label is unchanged: any comparison
square formerly outside the diagram either remains outside or receives
a label greater than every old label.

If $p_i+q-i$ is even, $A_i$ is fixed.
When $p_i>p_{i+1}$, the comparison at $(i+1,p_i)$ is with a
later new label or with $+\infty$, so the alternative of $H_i$
uses $(i,p_i)$. This is an old noncore beginning square;
$H_i$ joins that cycle and moves its beginning to $B_i$.
When $p_i=p_{i+1}$, the comparison is with an old label or zero,
so the alternative uses $(i+1,p_i+1)$.
If $i<\ell$, $H_i$ and $H_{i+1}$ form a closed cycle.
If $i=\ell$, $H_\ell$ forms a singleton open cycle with endpoints
$(\ell,p_\ell+2)$ and $(\ell+1,p_\ell+1)$.
Both lie beyond the core boundary, since $p_\ell+\ell>q$ for
a partition containing $\delta_q$.

If $p_i+q-i$ is odd, $B_i$ is fixed.
When $i>1$ and $p_{i-1}=p_i$, the alternative uses
$(i-1,p_i+2)$, giving the second member of the closed pair.
Otherwise the comparison at $(i-1,p_i+3)$ is with an old label,
an earlier new label, or zero, so the alternative uses $(i,p_i+3)$.
Here $A_i$ is a variable addable square of $p$.
By the boundary description in \cite[\S2.3]{PietC}, it is either
the ending square of an old open cycle or a vacant square with
$i+p_i+1=q+2$. In the first case $H_i$ extends the old cycle,
moving its ending two columns to the right. In the second case
$H_i$ is a new singleton core open cycle.

Each attachment meets one old cycle, while the new closed pairs and
core singletons are isolated, so distinct old cycles remain distinct.
An old core cycle retains its beginning on the core boundary;
an old noncore cycle retains both endpoints beyond it.
Thus the noncore cycles of $T$ are the transported noncore cycles
of $T'$, together with the singleton $\{n\}$ exactly when
$p_\ell=p_{\ell+1}$ and $p_\ell+q-\ell$ is even.

This splitting condition is constant on the source family.
Suppose it holds and write $p_\ell=p_{\ell+1}=h$.
Noncore moves preserve all fixed squares.
The absent square $(\ell,h+1)$ is fixed, so row $\ell$ cannot grow.
If $h>0$, the square $(\ell+1,h)$ is fixed and occupied, so
row $\ell+1$ cannot shrink; the partition inequalities prevent
row $\ell$ from shrinking or row $\ell+1$ from growing.
If $h=0$, neither row can shrink, and the fixed absent square
$(\ell,1)$ keeps row $\ell$ empty; the next row is then empty too.
Both row lengths therefore stay unchanged.
Involutivity shows that the condition also stays false when it
starts false.

Every old noncore endpoint in the first $\ell$ rows moves two columns
to the right; the other endpoints stay fixed.
Moving through any subset of the transported cycles therefore
produces exactly the shapes $p^I$ for $p\in K$.
When the additional singleton exists, moving through it replaces
$(\ell,p_\ell+2)$ by $(\ell+1,p_\ell+1)$ and produces the
corresponding $p^{II}$. Core and closed cycles give no choices
in $\mathcal F_q(T)$. This proves \eqref{eq:pieri-support}.

If $C'$ is a left cell of $W_m$, its product with the longest-element
singleton of $\mathfrak S_\ell$ is a parabolic left cell, since the
canonical basis factors over the two groups.
The ambient left cell $C$ containing that entire source cell satisfies
\begin{equation}\label{eq:sourcecell}
 \cellchar_C=J(\cellchar_{C'}\boxtimes\sgn_\ell),
 \qquad \widehat w\in C\quad(w\in C').
\end{equation}
This is \cite[Lemma~5.5]{GeckC}, also stated in
\cite[Lemma~4.7]{PietM}. The source singleton has character
$\sgn_\ell$ by the convention in Section~\ref{subsec:hecke}.

\begin{proposition}\label{prop:wall}
At $b=ra$, each left cell of $W_n$ is one combinatorial cell
$D_{r-1}(T)$.
\end{proposition}
\begin{proof}
\emph{Shape sets.}
The corrected inclusion writes a left cell as a disjoint union
$C=\coprod_i D_i$ of rank-$q$ combinatorial cells.
Each $D_i$ is a union of full recording fibres.
There cannot be two distinct recording tableaux $Q,Q'$ of the same
shape in $C$: the element with insertion pair $(Q',Q)$ and its inverse,
with pair $(Q,Q')$, would both belong to $C$, and that element would
not be an involution, contrary to \eqref{eq:cellgram}.
For any left cell $C'$ of $W_n$, each common shape of $C,C'$
therefore determines exactly one
element of $C\cap(C')^{-1}$. Consequently
\begin{equation}\label{eq:shapegram}
 \langle\cellchar_C,\cellchar_{C'}\rangle
       =|\mathcal S(C)\cap\mathcal S(C')|.
\end{equation}
Two self-pairings and the cross-pairing give
\begin{equation}\label{eq:equalshape}
 \cellchar_C=\cellchar_{C'}
       \quad\Longleftrightarrow\quad
 \mathcal S(C)=\mathcal S(C').
\end{equation}
For the forward implication, each shape set has cardinality equal
to that of their intersection. For the reverse implication, the
squared norm of $\cellchar_C-\cellchar_{C'}$ is zero.

\smallskip\noindent
\emph{Characters.}
We prove by strong induction on $n$ that
\begin{equation}\label{eq:shapecharacter}
 \cellchar_C=\sum_{p\in\mathcal S(C)}E_p.
\end{equation}
For $n=0$ the sole tableau has shape $\delta_q$ and
$E_{\delta_q}=1$.
For $n>0$, choose the normal form \eqref{eq:normalform} for a
constructible character. First treat the form without its final
sign. Choose a left cell $C'$ of $W_m$ affording $\phi$, and take
the particular target $C$ in \eqref{eq:sourcecell}. Since $m<n$,
the induction hypothesis applies to $C'$.

Write $C'=\coprod_{i\in I}D_i'$, choose $w_i\in D_i'$, and let
$\widehat D_i=D_q(Q^q(\widehat w_i))$.
The source-cell inclusion gives $\widehat w_i\in C$, and the
integer-wall inclusion gives $\widehat D_i\subseteq C$.
Expand $\cellchar_{C'}=\sum_{p\in\mathcal S(C')}E_p$ by induction
and apply \eqref{eq:pieri} linearly, retaining the multiplicities.
Its sum is $\cellchar_C$, which is multiplicity-free.
All coefficients in the expansion are nonnegative integers, and
distinct fixed-core shapes label distinct irreducibles.
Thus no target shape occurs twice.
The source components have disjoint shape sets by the first
paragraph of the proof. Applying \eqref{eq:pieri-support} to each
component now gives
\begin{equation}\label{eq:inducedshape}
 \cellchar_C=\sum_{i\in I}\ \sum_{p\in\mathcal S(\widehat D_i)}E_p,
\end{equation}
with pairwise disjoint displayed shape sets.

The sets $\widehat D_i$ are therefore disjoint and contained in $C$.
Each has one recording tableau of every shape in its shape set.
Using \eqref{eq:quotient} and \eqref{eq:inducedshape}, we obtain
\[
 \left|\coprod_{i\in I}\widehat D_i\right|
 =\sum_{i\in I}\sum_{p\in\mathcal S(\widehat D_i)}|\SDT_q(p)|
 =\sum_{i\in I}\sum_{p\in\mathcal S(\widehat D_i)}\dim E_p
 =\cellchar_C(1)=|C|.
\]
The union exhausts $C$, proving \eqref{eq:shapecharacter} for
this representative.

If the normal form has a final sign, use $Cw_0$.
Longest-element duality \cite[Lemma~4.6]{PietM} gives
$\cellchar_{Cw_0}=\cellchar_C\otimes\sgn$, and its recording
shapes are the transposes of those of $C$.
Equation~\eqref{eq:quotient} proves \eqref{eq:shapecharacter}
for this representative as well.
In either case \eqref{eq:equalshape} transfers the identity to
every cell with that character. Every cell character is
constructible, completing the induction.

\smallskip\noindent
\emph{The number of components.}
By \eqref{eq:constructible}, the irreducible support of $\cellchar_C$,
identified with shapes, is the shape set $K$ of one family
$\mathcal F_q(T)$. By \eqref{eq:shapecharacter}, it is also the
disjoint union of the shape sets of the components $D_i$ of $C$.
The integer $\kappa_p$ has one value $\kappa$ on $K$.
Equation~\eqref{eq:cubesize} gives $|K|=2^\kappa$.
Every component contains a shape in $K$, so the same equation
gives $2^\kappa$ shapes for each component. Disjointness forces
there to be exactly one component.
\end{proof}

\section{Proof of the theorem and ordered-group parameters}

For positive integer weights, Proposition~\ref{prop:finite} gives
part (1) for left and right cells, and Lemma~\ref{lem:joins} gives
the two-sided assertion.
On the wall, Proposition~\ref{prop:wall} and \eqref{eq:rankjoin} give
\[
 \sim_L=\LL_{r-1}\vee\LL_r.
\]
Inversion gives the right-hand statement. Joining the relations and
applying Lemma~\ref{lem:joins} at each rank gives
\[
 \sim_{LR}
  =(\LL_{r-1}\vee\LL_r)\vee(\RR_{r-1}\vee\RR_r)
  =\SSS_{r-1}\vee\SSS_r.
\]
This proves both parts for integer weights.

\begin{lemma}\label{lem:separate}
Let $\Lambda$ be a finitely generated ordered abelian group and
$S\subset\Lambda_{>0}$ a finite set. There is a homomorphism
$f:\Lambda\to\Z$ such that $f(s)>0$ for every $s\in S$.
\end{lemma}
\begin{proof}
For $S=\varnothing$ take the zero homomorphism. Otherwise $\Lambda$
is torsion-free, since a nonzero element and any positive multiple
have the same sign. Thus identify $\Lambda$ with $\Z^d$.

Suppose that zero belongs to the convex hull of $S$ in $\mathbb R^d$.
Choose a relation $0=\sum_i c_i s_i$, $\sum_i c_i=1$, $c_i>0$,
with the smallest possible number of terms.
The columns $(s_i,1)$ are linearly independent: a dependence would
permit a perturbation of the $c_i$, preserving both equations,
until one coefficient became zero and all others stayed nonnegative.
Consequently the coefficients are the unique solution of a
full-column-rank rational linear system and are rational.
Clearing denominators expresses zero as a nonempty sum of positive
elements of $\Lambda$, a contradiction.

Let $p$ be the point of that compact convex hull closest to zero.
Then $p\ne0$. For $s\in S$, the segment $p+t(s-p)$, $0\leq t\leq1$,
lies in the hull. Differentiating its squared norm at $t=0$ gives
$p\cdot(s-p)\geq0$, so $p\cdot s\geq\|p\|^2>0$.
A sufficiently close rational vector retains these finitely many
strict inequalities. Multiplying it by a common denominator gives
an integer linear functional positive on $S$.
\end{proof}

\begin{lemma}\label{lem:specialize}
For a finite Coxeter group with positive weights in a finitely generated
ordered abelian group $\Lambda$, a specialization to positive integer weights can
preserve the left, right, and two-sided preorders, together with any
specified finite list of strict inequalities between elements of $\Lambda$.
\end{lemma}
\begin{proof}
Construct the canonical basis over $\Z[\Lambda]$.
After extending scalars, bar invariance and triangular uniqueness
identify it with \eqref{eq:canonical}. Thus all its coefficients and
structure coefficients lie in $\Z[\Lambda]$.

Choose a finite set $S\subset\Lambda_{>0}$ containing the generator
weights, the specified positive differences, and the negatives of
all exponents occurring in the lower coefficients $p_{x,w}$.
For each nonzero coefficient of $C_z$ in a product $C_sC_w$,
also include $\gamma-\delta$ whenever $\gamma>\delta$ are distinct
exponents in its support. There are finitely many such data.

Apply Lemma~\ref{lem:separate} and specialize
$e^\gamma\mapsto v^{f(\gamma)}$.
The Hecke relations and bar involution are preserved, and the
lower terms in \eqref{eq:canonical} still have strictly negative
degree. Uniqueness identifies each specialized $C_w$ with the
canonical basis element for the weights $f\circ L$.
In each nonzero generator coefficient, distinct exponents remain
distinct, so that coefficient stays nonzero. Zero coefficients stay
zero. Hence the left generator graphs are identical.
The anti-involution $C_w\mapsto C_{w^{-1}}$ gives the right graphs;
their respective transitive closures give the three preorders.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Take $\Lambda=\Z a+\Z b\subseteq\Gamma$.
In part (1), preserve $a,b,b-ra,(r+1)a-b>0$ in
Lemma~\ref{lem:specialize}. The specialized weights satisfy
$rf(a)<f(b)<(r+1)f(a)$.
In part (2), preserving $a,b>0$ retains positive weights, and the
homomorphism preserves $f(b)=rf(a)$.
The integer-weight conclusions transfer along the identical
generator graphs.
\end{proof}

\section{Dominance and the two-sided preorder}

For partitions of the same integer, write $\lambda\unlhd\mu$ when
$\sum_{i\leq k}\lambda_i\leq\sum_{i\leq k}\mu_i$ for every $k\geq1$.
Write $\lambda\lhd\mu$ if $\lambda\unlhd\mu$ and $\lambda\ne\mu$.

\begin{remark}\label{rem:counterexample}
The dominance-order assertion in \cite[Remark~1.2(c$^+$)]{BGIL} is
false. In $W_5$, take $a=2$, $b=1$ and
\[
 x=(1,-2,-3,5,4),\qquad y=(-1,-4,3,-2,5).
\]
Then
\begin{equation}\label{eq:counterexample}
 \lambda_0(x)=(4,3,1,1,1)=:\lambda
 \ \lhd\ 
 \mu:=(5,2,2,1)=\lambda_0(y),
 \qquad x\not\leq_{LR}y.
\end{equation}
\end{remark}

\begin{proof}
\emph{A necessary shape order.}
Realize $\mathfrak S_{10}$ on the ordered alphabet
$-5<-4<\cdots<-1<1<\cdots<5$, and $W_5$ as the fixed subgroup
of its diagram involution. The central simple reflection has orbit length
one and the other four generators have orbit length two, giving
exactly the weights $b=1$, $a=2$.
After the conventional sign adjustment, Lusztig's folding formulas
\cite[\S9, (9.1)--(9.2)]{LusztigCells} express fixed-group structure
coefficients as graded traces on spaces whose graded dimensions are
the ambient structure coefficients.
A nonzero trace has nonzero ambient dimension.
The two canonical normalizations are related by
$\widetilde C_w=(-1)^{\ell(w)}C_w^\dagger$; their structure coefficients
differ by $(-1)^{\ell(x)+\ell(y)-\ell(z)}$.
Here each Coxeter length is taken in the group under consideration.
Thus vanishing is unchanged, and the preorder implication in
loc.\ cit.\ (9.2) applies in our convention.
A left or right preorder relation in $W_5$ therefore implies the
corresponding ambient two-sided relation.
By \cite[Theorem~3.3]{BGIL}, rank-zero domino shape agrees with
ordinary Robinson--Schensted shape under the embedding
\begin{equation}\label{eq:embedding}
 w\longmapsto\bigl(-w(5),\ldots,-w(1),w(1),\ldots,w(5)\bigr).
\end{equation}
The type-$A$ preorder is dominance on these shapes
\cite[Theorem~5.1 and Corollary~5.6]{GeckA}.
Geck indexes the cells by the transposes of their
Robinson--Schensted shapes; conjugation reverses dominance.
In our shape convention this gives
\begin{equation}\label{eq:necessary}
 u\leq_{LR}w\quad\Longrightarrow\quad
 \lambda_0(u)\unlhd\lambda_0(w).
\end{equation}

The two embedded words are
\[
 (-4,-5,3,2,-1,1,-2,-3,5,4),\qquad
 (-5,2,-3,4,1,-1,-4,3,-2,5).
\]
Their row-insertion calculations are given below.
A chain $(a_1,\ldots,a_k)$ starts with the letter inserted in row one;
for $j>1$, $a_j$ is bumped into row $j$, and the final $a_k$ is
appended at the end of row $k$.
\[
\begin{array}{c|l|l}
 \text{step}&\text{chain for }x&\text{chain for }y\\ \hline
 1&(-4)&(-5)\\
 2&(-5,-4)&(2)\\
 3&(3)&(-3,2)\\
 4&(2,3)&(4)\\
 5&(-1,2,3)&(1,4)\\
 6&(1)&(-1,1,2)\\
 7&(-2,-1,2,3)&(-4,-3,1,2)\\
 8&(-3,-2,-1,2,3)&(3)\\
 9&(5)&(-2,-1,4)\\
10&(4,5)&(5)
\end{array}
\]
The resulting insertion tableaux are
\[
\begin{array}{rrrr}
-5&-3&1&4\\[-1pt]
-4&-2&5&\\[-1pt]
-1&&&\\[-1pt]
2&&&\\[-1pt]
3&&&
\end{array}
\qquad\text{and}\qquad
\begin{array}{rrrrr}
-5&-4&-2&3&5\\[-1pt]
-3&-1&&&\\[-1pt]
1&4&&&\\[-1pt]
2&&&&
\end{array}.
\]
This verifies the two shapes in \eqref{eq:counterexample}.
Their prefix sums are $(4,7,8,9,10)$ and $(5,7,9,10,10)$.
The full dominance interval between them is
\begin{equation}\label{eq:interval}
 (4,3,1,1,1),\quad (4,3,2,1),\quad
 (5,2,1,1,1),\quad (5,2,2,1).
\end{equation}
Indeed the first two row lengths are forced to be $(4,3)$ or $(5,2)$;
the remaining three boxes can only give $(2,1)$ or $(1,1,1)$.
A tail $(3)$ would exceed the third prefix sum of $\mu$ after $(4,3)$,
and would violate the partition condition after $(5,2)$.
The second partition in \eqref{eq:interval} is the staircase
$\delta_4$; the third has core $\delta_3$, after removing the last
two boxes of its first row and the last two boxes of its first column.
Thus neither has empty $2$-core. Among rank-zero shapes,
$\lambda\lhd\mu$ is a cover.

Let $X$ and $Y$ be the full shape fibres of $\lambda$ and $\mu$.
By \eqref{eq:necessary}, every intermediate shape on a mixed
left/right path from $Y$ to $X$ lies between $\lambda$ and $\mu$.
The empty-core cover forces each to be one of the endpoints.
The first entrance into $X$ would therefore be a single generator
edge from $Y$ to $X$. We show that no such edge exists.

\smallskip\noindent
\emph{Descents and parity on the two fibres.}
The shape $\lambda$ has a unique domino tiling. Its vertical dominoes
are $\{(4,1),(5,1)\}$ and $\{(2,1),(3,1)\}$; the other three are
horizontal, in positions
$\{(1,1),(1,2)\}$, $\{(1,3),(1,4)\}$, and
$\{(2,2),(2,3)\}$. The bottom square forces the first vertical
domino, the third-row square then forces the second, and all remaining
pairs are forced successively by $(1,4)$, $(2,3)$, and $(1,1)$.
The tiling of $\mu=\lambda^{\transpose}$ is its
transpose, with three vertical dominoes.

Let $\operatorname{vert}(T)$ denote the number of vertical dominoes of a tableau.
The color-to-spin identity \cite[Lemma~8]{Lam} is
\[
 \negnum(w):=|\{i:w(i)<0\}|
       =\tfrac12\bigl(\operatorname{vert}(P^0(w))+\operatorname{vert}(Q^0(w))\bigr).
\]
It follows that $\negnum(u)=2$ for $u\in X$ and $\negnum(w)=3$
for $w\in Y$. The northwest domino of $P^0(w)$ is horizontal for $w\in X$ and
vertical for $w\in Y$. It is labelled $1$, whose orientation records
the sign of the letter with absolute value $1$: that letter is inserted
horizontally if positive and vertically if negative, and larger
letters do not move it. The criterion
$tw<w\Longleftrightarrow w^{-1}(1)<0$ for a left $t$-descent therefore gives
\begin{equation}\label{eq:t-sign}
 tu>u\quad(u\in X),\qquad tw<w\quad(w\in Y).
\end{equation}
Also
\begin{equation}\label{eq:parity}
 L(w)\equiv\negnum(w)\pmod2,
\end{equation}
because the long generators have even weight and each occurrence of
$t$ changes the parity of the number of negative letters.

\smallskip\noindent
\emph{Vanishing of all crossing coefficients.}
Fix $u\in X$ and $w\in Y$.
The descent eigenvalue equation is $N_tC_w=vC_w$.
Comparing the coefficient of $N_u$, using $tu>u$, gives
\begin{equation}\label{eq:improved}
 p_{u,w}=v^{-1}p_{tu,w}.
\end{equation}
The case $tu=w$ cannot occur: the leading term of $C_tC_u$ would
give $w\leq_{LR}u$, contrary to \eqref{eq:necessary}.
Therefore
\begin{equation}\label{eq:degree}
 \deg p_{u,w}\leq-2
\end{equation}
whenever the coefficient is nonzero.

Multiplication by $C_t$ on $C_w$ is scalar, as is multiplication by
$C_s$ if $sw<w$. Suppose $s=s_i$ and $sw>w$. The generator formula is
\begin{equation}\label{eq:generator}
 C_sC_w=C_{sw}+\sum_{\substack{z<w\\sz<z}}M^s_{z,w}C_z.
\end{equation}
The leading term cannot belong to $X$, since $s_i$ preserves
$\negnum$. The remaining coefficients are bar invariant. Their defining recursion
\cite[\S\S3--4 and~6]{LusztigCells} is
\begin{equation}\label{eq:recursion}
 M^s_{u,w}
 +\sum_{\substack{u<z<w\\sz<z}}p_{u,z}M^s_{z,w}
 -v^{L(s)}p_{u,w}\ \in\ v^{-1}\Z[v^{-1}]
\end{equation}
when $u<w$ and $su<u$; otherwise the lower coefficient is zero.
For fixed $s,w$, the same recursion gives
$\deg M^s_{z,w}\leq L(s)-1$ for every nonzero lower coefficient,
by downward induction in $z<w$.
Indeed, each middle term $p_{z,z'}M^s_{z',w}$ with $z<z'<w$
has degree at most $-1+(L(s)-1)=L(s)-2$ by induction,
while $v^{L(s)}p_{z,w}$ has degree at most $L(s)-1$.
The recursion determines the nonnegative-degree part of $M^s_{z,w}$
and gives the bound, including the initial case of an empty sum.
Bar invariance bounds its least exponent from below by $1-L(s)$.

Return to $u\in X$. Here $L(s)=2$, so every summand in the middle of
\eqref{eq:recursion} has degree at most $-1+1=0$.
By \eqref{eq:degree}, the last term has degree at most zero as well.
The coefficient of $v$ in $M^s_{u,w}$ is therefore zero, and bar
invariance eliminates $v^{-1}$.

To determine the constant term, consider the ring automorphism
\[
 \sigma(v)=-v,\qquad \sigma(N_z)=(-1)^{L(z)}N_z.
\]
The quadratic relation is preserved because
$\sigma(v^{L(s)}-v^{-L(s)})=(-1)^{L(s)}
(v^{L(s)}-v^{-L(s)})$. The braid relations have equal total
weight on both sides, and $\sigma$ commutes with bar.
Canonical-basis uniqueness gives
$\sigma(C_z)=(-1)^{L(z)}C_z$.
Applying $\sigma$ to \eqref{eq:generator} and comparing the coefficient
of $C_u$ yields
\[
 M^s_{u,w}(-v)=(-1)^{L(s)+L(w)-L(u)}M^s_{u,w}(v).
\]
By \eqref{eq:parity} the exponent on the right is odd.
Thus the constant coefficient vanishes.
The only possible exponents were $-1,0,1$, so $M^s_{u,w}=0$.

There is no left generator edge from $Y$ to $X$. Inversion preserves
both shapes, so there is no right generator edge either. The required
path cannot exist, proving \eqref{eq:counterexample}.
\end{proof}

\end{document}